\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\RequirePackage[unicode,bookmarksnumbered,pdfdisplaydoctitle,
  colorlinks,allcolors=kiwilink]{hyperref}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\newcommand{\provenance}{\declaration{Provenance and use of AI}}
\newcommand{\funding}{\Needspace{3\baselineskip}\declaration{Funding and competing interests}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\kiwirunningheads

\newcommand{\volumeExponent}{p}
\kiwititle{Volume products of subspaces}{The minimum volume product of a real subspace of \texorpdfstring{$L_{\volumeExponent}$}{Lp} for \texorpdfstring{$1<\volumeExponent<2$}{1 < p < 2}}
\kiwiauthor
\date{January 2, 2027}

\begin{document}
\begin{abstract}
The unit ball of a real $n$-dimensional subspace of $L_p$, $1<p<2$, has volume product at least that of the unit ball of $\ell_p^n$, with equality precisely for its linear images. For finite sums of powers of linear forms, we represent the two factors by opposite determinant moments of a stable random matrix. Averaging over the labels of a Poisson process gives a sharp comparison of mixed discriminants. We apply the resulting moment inequality to the limiting matrix for an arbitrary subspace.
\end{abstract}
\maketitle

\section{Introduction}

The symmetric Mahler problem asks how small the product of the volumes of an origin-symmetric convex body and its polar can be. The conjectured minimum in $\mathbb R^n$ is $4^n/n!$, the value for the cube and its polar, the cross-polytope~\cite{FMZ}. For zonoids, which are limits of sums of segments, Reisner~\cite{Reisner} proved the bound with equality precisely for parallelepipeds. See also Gordon, Meyer and Reisner~\cite{GMR}. By polarity this settles the problem for unit balls of real subspaces of $L_1$, whose polars are zonoids. At $p=2$ all such balls are ellipsoids and their products coincide.

What is the sharp bound at a fixed intermediate value of $p$? Problem~12 of the AIM workshop~\cite{AIM} asks whether the coordinate space $\ell_p^n$ minimizes the product among $n$-dimensional subspaces of $L_p$ for $1<p<2$. We use real spaces and linear isometric embeddings throughout.

Write $|K|$ for Lebesgue volume, $\|\cdot\|_K$ for the norm with unit ball $K$, and
\[
K^\circ=\{y\in\mathbb R^n:\langle x,y\rangle\le1\ \text{for all }x\in K\}.
\]
The product $\mathcal P(K)=|K|\,|K^\circ|$ is unchanged by invertible linear maps. Let $B_p^n$ be the unit ball of $\ell_p^n$.

\begin{theorem}\label{thm:main} Let $n\ge1$, $1<p<2$, $q=p/(p-1)$, and let $K$ be the unit ball of an $n$-dimensional subspace of $L_p$ in linear coordinates. Then
\[
\boxed{\quad \mathcal P(K)\ \ge\ |B_p^n|\,|B_q^n| .\quad}
\]
Equality holds precisely for invertible linear images of $B_p^n$.
\end{theorem}

The bound $4^n/n!$ was already known for this entire class. By
Bretagnolle, Dacunha-Castelle and Krivine~\cite[Lemma~1, p.~238]{BDK}, real subspaces
of $L_p$ for $1<p<2$ embed isometrically in $L_1$. Thus $K^\circ$
is a zonoid and Reisner's theorem applies. Karasev~\cite[Theorem~4.2]{ref1} proved the same bound for hyperplane sections and projections of $\ell_p$ balls. The manuscript~\cite[Theorem 1.1]{Mahler} claims a proof for all origin-symmetric convex bodies, with equality precisely for invertible linear images of Hanner polytopes. For $n\ge2$, the sharp constant in Theorem~\ref{thm:main} is strictly larger than $4^n/n!$, so none of these bounds implies our result. At the endpoint $p=1$, Schejter~\cite{Complex} claims that among complex zonoids the minimizers are exactly the invertible complex-linear images of the polydisc.

\subsection{Comparing the two volumes}
Write $Z_p=K^\circ$. Its support function has the form
\[
 h_{Z_p}(x)=\|x\|_K=\left(\int_{S^{n-1}} |x\cdot u|^p\,d\sigma(u)\right)^{1/p}
\]
for a finite measure $\sigma$, as we show in Section~\ref{sec:all}. If $\sigma$ is even and isotropic, meaning $\int uu^{\mathsf T}\,d\sigma(u)=I$, the inequalities of Ball and Barthe~\cite{Ball,Barthe}, in the formulation of Lutwak, Yang and Zhang~\cite[Theorems 1--2]{LYZ}, give
$|Z_p^\circ|\le |B_p^n|$ and $|Z_p|\ge |B_q^n|$.
The directions of these estimates prevent us from multiplying them to bound the product below. For finite generators, Campi and Gronchi~\cite[Theorems 4.3--4.4]{CG} minimize $|Z_1|/|Z_p|$ and $|Z_p^\circ|\,|Z_1|$ using the same generating segments for both exponents. A lower bound on each leaves their quotient undetermined.

\subsection{Proof strategy}
For finite sums of $p$-th powers we construct a positive definite random matrix $S$ such that
\[
 |K|=c_{n,p}\,\mathbb E[(\det S)^{-1/2}],\qquad
 |K^\circ|=c'_{n,p}\,\mathbb E[(\det S)^{1/2}].
\]
Gaussian integration gives the first identity. For the second we change variables by the gradient of $\|x\|_K^p$ and express the Jacobian using the same random matrix. The central estimate, for $0<\beta<\alpha=p/2$, is
\[
 \mathbb E[(\det S)^\beta]\,\mathbb E[(\det S)^{-\beta}]
 \ge \left(\frac{\sin(\pi\beta)}{\alpha\sin(\pi\beta/\alpha)}\right)^n .
\]
To compare the two moments we use the ratio of the determinants of $S$ and an independent copy $T$. We express this ratio to the power $\beta$ as an integral of mixed discriminants. Each argument can be bounded in turn by conditioning on the union of two Poisson processes and varying the label of one point. This comparison detects strict inequality whenever the generating directions lie on more than $n$ lines. We retain that strictness under approximation by applying the moment bound directly to the limiting matrix.

\section{Stable matrices}
\label{sec:stable}

For the moment comparison we allow any $0<\alpha<1$. Let $\sigma$ be a finite positive measure on $S^{n-1}$ whose support spans $\mathbb R^n$. We take a Poisson point process $(t_i,u_i)$ on $(0,\infty)\times S^{n-1}$ of intensity
\[
\frac{\alpha}{\Gamma(1-\alpha)}\,t^{-1-\alpha}\,dt\,d\sigma(u)
\]
and set
\[
S=\sum_i t_i u_i u_i^{\mathsf T} .
\]
The sum is finite in trace almost surely. Small jumps have finite expected sum and there are only finitely many large ones. Each open set of positive $\sigma$-measure receives infinitely many small jumps almost surely. Applying this simultaneously to a countable base shows that the sampled directions are almost surely dense in $\operatorname{supp}\sigma$. Thus $S$ is positive definite. For the Poisson Laplace formula, mapping and independent marking used below, see Last and Penrose~\cite[Theorems 3.9, 5.1 and 5.8]{LP}. The Laplace formula gives
\begin{equation}\label{eq:laplace}
\mathbb E e^{-x^{\mathsf T} Sx}=\exp\left(-\int|u\cdot x|^{2\alpha}\,d\sigma(u)\right).
\end{equation}
Here integration by parts gives $\frac{\alpha}{\Gamma(1-\alpha)}\int_0^\infty(1-e^{-bt})t^{-1-\alpha}\,dt=b^\alpha$.

Let $T$ be an independent copy. For any $r>0$ the matrix $S+rT$ comes from the union of the first process and the second with jump sizes multiplied by $r$. Their intensities are in the ratio $1:r^\alpha$. Equivalently, given the unlabeled union, the labels identifying the first process are independent Bernoulli variables of parameter
\begin{equation}\label{eq:mark}
\pi_r=(1+r^\alpha)^{-1}.
\end{equation}
This follows from the independent marking theorem~\cite[Theorem 5.8]{LP} applied to the sum intensity.

\section{A mixed discriminant inequality}

Let $D(A_1,\ldots,A_n)$ denote the symmetric multilinear polarization of determinant, normalized by $D(A,\ldots,A)=\det A$. It is invariant under simultaneous orthogonal conjugation and is nonnegative on positive semidefinite inputs. To see positivity, expand each input into positive rank-one terms and use
\[
D(v_1v_1^{\mathsf T},\ldots,v_nv_n^{\mathsf T})=\frac{1}{n!}\det[v_1,\ldots,v_n]^2 .
\]
Thus it is increasing in each slot in the positive semidefinite order when all inputs are positive semidefinite.

For $0\le x\le1$ let
\[
g_r(x)=\frac{x}{x+r(1-x)},\qquad
B_r=(S+rT)^{-1/2}S(S+rT)^{-1/2},\qquad B=B_1 .
\]
Each $g_r$ is operator monotone on $[0,1]$. For $r\ne1$, use
\[
g_r(X)=\frac1{1-r}\left(I-r(rI+(1-r)X)^{-1}\right)
\]
and order reversal under inversion. For the remaining case, $g_1(X)=X$.

\begin{lemma}\label{lem:mixed} For $0\le k\le n$ and $r_1,\ldots,r_k>0$,
\begin{equation}\label{eq:mixed}
\mathbb E D(g_{r_1}(B),\ldots,g_{r_k}(B),I^{[n-k]})
\ \ge\ \prod_{j=1}^k\pi_{r_j},
\end{equation}
where the notation $I^{[l]}$ means $l$ identity slots. If $k\ge2$ and some two parameters are unequal, inequality is strict unless $\operatorname{supp}\sigma$ is contained in the union of $n$ lines through the origin.

\end{lemma}
\begin{proof}
We replace each $g_{r_j}(B)$ in turn by $\pi_{r_j} I$, taking a lower bound in expectation at each step. To treat a parameter $r$ we first change coordinates so that $g_r(B)$ becomes $B_r$. For $r>0$ put
\[
C=B+r(I-B),\qquad O=(S+rT)^{-1/2}(S+T)^{1/2} C^{1/2}.
\]
Since $(S+T)^{1/2}C(S+T)^{1/2}=S+rT$, the matrix $O$ is orthogonal. Direct substitution yields
\begin{equation}\label{eq:change}
B_r=O g_r(B)O^{\mathsf T},\qquad
g_{s/r}(B_r)=O g_s(B) O^{\mathsf T}\quad (s>0)
\end{equation}
by $g_a\circ g_b=g_{ab}$. In particular the first input in \eqref{eq:mixed} becomes $B_r$ when $r=r_1$, every other input becomes $g_{r_j/r}(B_r)$ and identity inputs are unchanged.

For $k\ge1$ we take $r=r_1$ and condition on the unlabeled union of the processes defining $S+rT$. With $A=S+rT$ and $(t_i,u_i)$ now denoting the points of the union, set $v_i=\sqrt{t_i} A^{-1/2}u_i$, $V_i=v_i v_i^{\mathsf T}$. By \eqref{eq:mark},
\[
\sum_i V_i=I,\qquad B_r=\sum_i\eta_i V_i,\qquad
\eta_i\ \text{independent Bernoulli}(\pi_r).
\]
For each $i$ define
\[
H_i(X)=D(V_i,g_{r_2/r}(X),\ldots,g_{r_k/r}(X),I^{[n-k]}).
\]
This is increasing on $0\le X\le I$ by the two monotonicity properties. Keeping all labels except $\eta_i$ fixed and writing $X_i=\sum_{j\ne i}\eta_j V_j$, we obtain
\begin{equation}\label{eq:conditional}
\mathbb E_{\eta_i}\big[(\eta_i-\pi_r)H_i(B_r)\big]
=\pi_r(1-\pi_r)\big[H_i(X_i+V_i)-H_i(X_i)\big]\ge0 .
\end{equation}
Since $0\le H_i\le D(V_i,I^{[n-1]})=\operatorname{tr}V_i/n$ and the bounds sum to one, we can sum the conditional inequalities and take full expectations. Multilinearity gives
\[
\begin{aligned}
0&\le\sum_i\mathbb E[(\eta_i-\pi_r)H_i(B_r)]\\
 &=\mathbb E D(B_r-\pi_r I,g_{r_2/r}(B_r),\ldots,g_{r_k/r}(B_r),I^{[n-k]}).
\end{aligned}
\]
Conjugating all arguments back by \eqref{eq:change} gives
\[
\begin{aligned}
&\mathbb E D(g_{r_1}(B),\ldots,g_{r_k}(B),I^{[n-k]})\\
&\qquad\ge\pi_r\,\mathbb E D(g_{r_2}(B),\ldots,g_{r_k}(B),I^{[n-k+1]}).
\end{aligned}
\]
The right side now uses the original joint law of $S,T$, so we may repeat the argument with a new parameter. The case $k=0$ follows from $D(I,\ldots,I)=1$, completing the induction.

By symmetry of $D$ we may leave two unequal parameters until last. Every preceding step introduces a positive factor $\pi_{r_j}$, so strictness in this last comparison suffices. Take $k=2$, $r=r_1$ and $a=r_2/r\ne1$. In \eqref{eq:conditional} the difference is
\[
D(V_i,g_a(X_i+V_i)-g_a(X_i),I^{[n-2]}).
\]
With $L=aI+(1-a)X_i$, the second matrix is
\[
\frac{a}{1+(1-a)v_i^{\mathsf T} L^{-1}v_i}\,(L^{-1}v_i)(L^{-1}v_i)^{\mathsf T}
\]
by rank-one inversion. The denominator equals $\det(L+(1-a)V_i)/\det L>0$. Since $a\ne1$, the vectors $v_i$ and $L^{-1}v_i$ are independent exactly when $v_i$ is not an eigenvector of $X_i$. In that case we complete them to a basis. Expanding each identity in an orthonormal basis of the span of the two vectors and its orthogonal complement gives a strictly positive term in the rank-one formula.

If the directions do not lie in $n$ lines, almost surely the unlabeled process also has this property by density, and the invertible change defining $v_i$ preserves it. Thus some pair $v_i,v_j$ is neither parallel nor orthogonal, since at most $n$ lines can be pairwise orthogonal. The pair can be chosen before revealing the labels. We order the points by decreasing jump size (almost surely no ties) and take the first qualifying pair in order of increasing larger index, breaking ties by the smaller index. Once we fix all the labels except $\eta_i,\eta_j$, at least one choice of $\eta_j$ makes $v_i$ not an eigenvector of $X_i$. Changing $\eta_j$ from zero to one adds $V_jv_i$ to $X_i v_i$, and $V_jv_i$ is not parallel to $v_i$. Both choices have positive probability, proving strictness. \end{proof}

\section{Opposite determinant moments}

\begin{proposition}\label{prop:moments}
For the matrix $S$ of Section~\ref{sec:stable} and $0<\beta<\alpha$,
\begin{equation}\label{eq:moments}
 \mathbb E[(\det S)^\beta]\,\mathbb E[(\det S)^{-\beta}]
 \ge\left(\frac{\sin(\pi\beta)}{\alpha\sin(\pi\beta/\alpha)}\right)^n .
\end{equation}
Equality holds if and only if $\operatorname{supp}\sigma$ lies in the union of $n$ lines through the origin.
\end{proposition}

\begin{proof}
The left side may be infinite. All expectations below are of nonnegative quantities.
For $0<\beta<\alpha$ and $0<x<1$ one has
\[
\left(\frac{x}{1-x}\right)^\beta
=\frac{\sin(\pi\beta)}{\pi}\int_0^\infty r^{\beta-1}g_r(x)\,dr
\]
by the beta integral. Both $B$ and $I-B=(S+T)^{-1/2}T(S+T)^{-1/2}$ are positive definite. The spectral theorem therefore gives, with $b_\beta=\sin(\pi\beta)/\pi$,
\[
 [B(I-B)^{-1}]^\beta=b_\beta\int_0^\infty r^{\beta-1}g_r(B)\,dr.
\]
The determinant on the left equals $(\det S/\det T)^\beta$. By independence, multilinearity and Lemma~\ref{lem:mixed},
\[
\begin{aligned}
 &\mathbb E[(\det S)^\beta]\,\mathbb E[(\det S)^{-\beta}]\\
 &= b_\beta^n \int_{(0,\infty)^n}
 \mathbb E D(g_{r_1}(B),\ldots,g_{r_n}(B))
 \prod_{j=1}^n r_j^{\beta-1}\,dr_1\cdots dr_n\\
 &\ge\left(b_\beta\int_0^\infty \frac{r^{\beta-1}}{1+r^\alpha}\,dr\right)^n
 =\left(\frac{\sin(\pi\beta)}{\alpha\sin(\pi\beta/\alpha)}\right)^n .
\end{aligned}
\]
For the integral identity we first integrate over $[1/M,M]$ in each argument, then use continuity of the determinant and monotone convergence of the nonnegative mixed discriminant integrals. The final evaluation uses $s=r^\alpha$ and the beta integral.

For $n\ge2$ the tuples with all parameters equal form a null set. The lemma gives strictness off this set if the support lies on more than $n$ lines. In the scalar case the single replacement step is exact since $H_i$ is constant. For a spanning measure on $n$ lines, splitting the process by line writes $S$ as a fixed invertible congruence of a diagonal matrix with independent scalar stable entries. In the determinant ratio the congruence factors cancel, and each scalar factor attains equality.
\end{proof}

\section{Converting the volume product}

We return to $\alpha=p/2$ and set
\[
 C_{n,p}=\frac{(2\pi(p-1)/p)^n}{\Gamma(1+n/p)\Gamma(1+n/q)}.
\]
\begin{proposition}\label{prop:volumes}
Suppose
\[
F(x)=\|x\|_K^p=\sum_{i=1}^m |a_i\cdot x|^p
\]
for nonzero vectors $a_1,\ldots,a_m$ spanning $\mathbb R^n$. For the matrix $S$ associated with $\sigma=\sum_i|a_i|^p\delta_{a_i/|a_i|}$ we have
\begin{equation}\label{eq:volume}
 \mathcal P(K)=C_{n,p}\,\mathbb E[(\det S)^{1/2}]\,\mathbb E[(\det S)^{-1/2}].
\end{equation}
\end{proposition}
\begin{proof}
Splitting the process according to the summands of $\sigma$, with separate labels even for coincident atoms, gives
\[
S=\sum_{i=1}^m s_i a_i a_i^{\mathsf T}
\]
in law. The variables $s_i$ are independent and positive. By the scalar form of \eqref{eq:laplace}, dividing the total jump size of the $i$th process by $|a_i|^2$ gives $s_i$ with $\mathbb E e^{-t s_i}=e^{-t^\alpha}$. Gaussian integration in \eqref{eq:laplace} now gives
\begin{equation}\label{eq:gauss}
\Gamma(1+n/p)|K|=\int e^{-F(x)}\,dx
=\pi^{n/2}\mathbb E[(\det S)^{-1/2}].
\end{equation}

For the polar, away from the finitely many exceptional hyperplanes $a_i\cdot x=0$,
\[
D^2 F(x)=p(p-1)\sum_i |a_i\cdot x|^{p-2}a_i a_i^{\mathsf T} .
\]
By the rank-one determinant expansion, each variable $s_i$ occurs with exponent at most one in $\det S$. Differentiating the scalar Laplace transform gives $\mathbb E s_i e^{-t s_i}=\alpha t^{\alpha-1}e^{-t^\alpha}$ for $t>0$. At $t=(a_i\cdot x)^2$ the extra factor is $\alpha |a_i\cdot x|^{p-2}$. Multiplying over the $n$ indices in each determinant term and using independence gives
\begin{equation}\label{eq:hessian}
e^{-F(x)}\det D^2 F(x)
=\left(\frac{p(p-1)}{\alpha}\right)^n
\mathbb E\big[(\det S)e^{-x^{\mathsf T} Sx}\big].
\end{equation}

For each $y$, strict convexity and superlinear growth give a unique minimum of $F(x)-y\cdot x$. Thus $y=\nabla F(x)$ is a bijection. For $x\ne0$, the gradient of the norm at $x$ is a supporting functional of dual norm one, so
\[
 \|\nabla F(x)\|_{K^\circ}=p\|x\|_K^{p-1},\qquad
 (\|\nabla F(x)\|_{K^\circ}/p)^q=F(x).
\]
These identities hold at zero as well. We change variables on each open chamber, where the Hessian is positive definite. To check that this covers almost every $y$, we stratify the hyperplanes by which of the forms vanish and the signs of the rest. On each lower-dimensional stratum the gradient restricts to a smooth map, since the vanished forms contribute identically zero to it. Its image has $n$-dimensional measure zero. Thus by \eqref{eq:hessian}, Tonelli and Gaussian integration,
\begin{equation}\label{eq:dual}
\begin{aligned}
p^n\Gamma(1+n/q)|K^\circ|
&=\int e^{-(\|y\|_{K^\circ}/p)^q}\,dy\\
&=\int e^{-F(x)}\det D^2 F(x)\,dx\\
&=[2(p-1)]^n\pi^{n/2}\mathbb E[(\det S)^{1/2}].
\end{aligned}
\end{equation}
Combining \eqref{eq:gauss} and \eqref{eq:dual} gives \eqref{eq:volume}.
\end{proof}

The assumption $p>1$ gives $1/2<\alpha$, so Proposition~\ref{prop:moments} applies with $\beta=1/2$. The coordinate vectors give $K=B_p^n$ and equality in \eqref{eq:moments}. For the finite sums of Proposition~\ref{prop:volumes}, combining \eqref{eq:moments} with \eqref{eq:volume} therefore gives the bound of Theorem~\ref{thm:main}. Explicitly, substituting into \eqref{eq:volume} gives
\[
\frac{(4\pi(p-1)/(p^2\sin(\pi/p)))^n}
{\Gamma(1+n/p)\Gamma(1+n/q)}
=|B_p^n|\,|B_q^n|
\]
by the gamma reflection formula and $|B_s^n|=(2\Gamma(1+1/s))^n/\Gamma(1+n/s)$.

\section{All subspaces and equality}
\label{sec:all}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose representatives $f_1,\ldots,f_n$ of a basis of the subspace in $L_p(\mu)$ and set $f=(f_1,\ldots,f_n)$. Since $|f|^p\le \sum_i|f_i|^p$, the measure $|f|^p\,d\mu$ is finite even when $\mu$ is infinite. Its pushforward under $\omega\mapsto f(\omega)/|f(\omega)|$ on $\{f\ne0\}$ is a finite measure $\sigma$ on the sphere satisfying
\[
\|x\|_K^p=\int |u\cdot x|^p\,d\sigma(u).
\]
Its support spans since this is a norm. Let $\sigma_j$ be the pushforwards under finite-valued Borel maps of the sphere to itself tending uniformly to the identity. Uniform continuity of $|u\cdot x|^p$ on the product of spheres gives uniform convergence of the corresponding norm powers on the unit sphere. Their limit has a positive minimum there, so the approximants define norms for large $j$. Their balls lie between $(1-\epsilon_j)K$ and $(1+\epsilon_j)K$ for some $\epsilon_j\downarrow0$. Taking polars reverses inclusion and inverts the scale factors, proving convergence of both volumes.

Applying the same maps to the directions in the independent processes for $S,T$ leaves their jump sizes unchanged. The resulting matrices $S_j,T_j$ have the laws for $\sigma_j$ by the mapping theorem and converge almost surely because the jump sizes are summable. Proposition~\ref{prop:volumes}, Fatou's lemma and Proposition~\ref{prop:moments} give, in order,
\[
\begin{aligned}
 \mathcal P(K)&=\lim_j C_{n,p}\,\mathbb E\sqrt{\det S_j/\det T_j}\\
 &\ge C_{n,p}\,\mathbb E\sqrt{\det S/\det T}
 \ge |B_p^n|\,|B_q^n|.
\end{aligned}
\]
The second inequality applies to the limiting measure itself and is strict unless its support lies on $n$ lines. Since the support spans, these lines give independent directions. Absorbing the masses on them into the corresponding linear forms exhibits $K$ as a linear image of $B_p^n$. Conversely, every such image attains equality by linear invariance.
\end{proof}

\begin{remark}
For any finite spanning list of generators, the norms in Proposition~\ref{prop:volumes} converge uniformly on the sphere as $p\downarrow1$ to the sum of the absolute values of the forms. Hence the inequality passes to polars of zonotopes and, by approximation, to all full-dimensional origin-symmetric zonoids. This limit gives Reisner's bound. His characterization of equality requires a separate argument at the endpoint.
\end{remark}

\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
Theorem~\ref{thm:main}, including its equality statement, is formalized in Lean in the module \texttt{LpVolumeComparison} for finite-dimensional real subspaces of $L_p$. The ambient measure need not be finite.

The \href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/R192-SCOPE.md}{formalization notes}
in the \href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/results/discrete-geometry-and-tilings/r192-lp-subspaces-volume-product/PROOF.md}{archived version}~\cite{Archive}
give the precise scope and sources of the Lean proof.

To accommodate Hexagon's file-count limit, the sources of the
118 project modules are stored
as JSON data in \path{anc/formalization/sources.json}. Running
\texttt{python3 anc/replay.py} from the extracted ZIP's root directory
automatically reconstructs the original source files, verifies their
SHA-256 checksums and replays the proofs.

The file \path{anc/chronology.json} contains the original proof of
Theorem~\ref{thm:main}, including its equality cases,
and the GitHub record of the merge of 14~December 2026
(commit \texttt{4692548f90}).

\Needspace{18\baselineskip}
\provenance
This paper adapts the proof in my archive~\cite{Archive}, whose mathematical
texts are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

I asked small swarms of AI agents to identify open problems in
mathematics and try to solve them. OpenAI's GPT-6.3 and GPT-6.2 Astra
agents did most of the work on the proofs, formalized the results in
Lean and drafted and revised the manuscript. I credit the agents with
all the key new ideas. Anthropic's Claude Fable 5.2
reviewed the arguments and the exposition.

I am an MSc student in mathematics and am not affiliated with any
research group. This topic is outside my area of expertise, and I do
not understand most of the arguments in this paper. Nevertheless, I
had independent agents check the arguments line by line and later
had them formalize the theorems in Lean, so I believe that what I present is correct.

Other models helped maintain the repository. \par\smallskip
An earlier draft of this paper appeared in version~4.0.0 of the archive on 31 December 2026 (\doiref{10.5281/zenodo.25844374}).

\funding
I received no external funding for this work and have no competing
interests to declare.\par

\Needspace{24\baselineskip}

\end{document}